\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,pdfauthor={Nazeeh Abdul-Hadi},
pdftitle={Shifted Gram squares for two-copy quantum cloning}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\av}{\mathop{\rm Av}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\eps}{\varepsilon}
\newcommand{\rev}{\mathrm{rev}}
\newcommand{\iu}{\mathrm i}
\newcommand{\cS}{\mathcal S}
\newcommand{\cQ}{\mathcal Q}

\newcommand{\DT}{\mathcal D}
\newcommand{\PP}{\mathcal P}
\newcommand{\RR}{\mathcal R}

\newcommand{\pricetag}{0.5748897384}
\newcommand{\Ttrial}{2.2995589536}
\title[Shifted squares in two-copy cloning]{Shifted Gram squares for two-copy quantum cloning}
\author{Nazeeh Abdul-Hadi}
\date{December 2026}
\keywords{Quantum cloning game, parallel repetition, Bell projections,
Gram matrices, variational bounds}
\begin{document}
\begin{abstract}
The winning probability of the unrestricted two-copy quantum
cloning game is strictly less than $\pricetag$. An explicit strategy
from prior work gives $0.5748151562\ldots$. The gap is now less
than $0.0000745822$. The upper bound uses a variational comparison
in which each of three large families of vectors is translated
by combinations of shorter words. Positive definiteness of the
remaining quadratic forms gives a linear bound in the original
pairings. One-sided eigenvector equations
at a trial value permit a further cancellation. We control the
error of using that value by an explicit slope estimate. The
computations use integer matrices and rational elimination.
The argument allows coupled channels, arbitrary referee states
and unbounded finite local dimensions.
\end{abstract}
\maketitle

\section{Introduction}
The referee holds two qubits $R_1,R_2$ in an arbitrary joint
state with finite systems belonging to Alice and Bob. A
uniform string $x\in\{0,1\}^2$, independent of this state,
is given in full to both players. Without communication each
player applies a local channel depending on $x$ and returns two
qubits. In position $j$ the referee tests $R_j$ and the
corresponding qubit from Alice if $x_j=0$ or Bob if $x_j=1$
against the normalized Bell vector
$(|00\rangle+|11\rangle)/\sqrt2$. Winning requires both
projections to succeed~\cite{CES,NF}. Denote the supremum of
the winning probability by $\omega_2$.

\begin{theorem}\label{th:main}
Let $\tau$ be the root in $(9,10)$ of $t^3-14t^2+47t-26$.
Then
\[
  0.57481515620 < \frac{\tau}{16}\le \omega_2 < \pricetag .
\]
\end{theorem}

Naig and Fenner~\cite{NF} established the lower and upper
bounds $(5+\sqrt{17})/16$ and $(11+\sqrt{65})/32$. The
lower endpoint in Theorem~\ref{th:main} is due to prior work
\cite{Xiang,Patel}. Peng~\cite{Binary} credits skippyssk
with the three-cycle strategy. We give its short verification
in Section~\ref{sec:lower}. The upper bound builds on Pauli
moment methods~\cite{Patel,Peng}, variational
inequalities~\cite{Var} and signed diagonal comparisons
\cite{Res,Corr}. The previous upper endpoint in~\cite{Corr}
is $0.574891571658\ldots$.

In a proof by sums of squared norms, some of the vectors
enter in many different places. Dropping the squares separately
loses these dependencies. We use the same short words in
two roles. They enter the original families of squared
norms and they supply translations for longer words. This
allows us to retain cross terms between long and short words.
For the three families used here the numbers of short words
are $34,18,6$. The new comparison also uses the eigenvector
identity on either side of a moment separately. It is important
to charge for its dependence on the unknown optimum.

We first give the reduction to vectors and the comparison for
general translations. Sections~\ref{sec:terms}--\ref{sec:eval}
specify the expansion and the integer computations. All data and
the checking programs are available in~\cite{Data}. The gap
in Theorem~\ref{th:main} remains open.

\section{Accepted vectors and variations}\label{sec:vectors}
We recall the variational argument~\cite{Var} to make the
hypotheses on the moments precise. Use the indices $0,1,2,3$
for the questions in binary order. In formulas for vectors
$\ip\cdot\cdot$ denotes the real part of the inner product.

\subsection{A maximizing sequence}
By Stinespring dilation one may take each response to be a
unitary followed by discarding private registers. For each
player, enlarge the private output enough for all four
dilations, embed the original input in a space of that same
total dimension, and extend each isometry to a unitary.
Conversely, such enlarged strategies are allowed.
Write $P_x$ for the joint Bell projection at $x$ pulled
back through the two unitaries. For fixed responses the best
score $p$ is the largest eigenvalue of $\sum_xP_x/4$.
The map from the external direct sum of the four ranges
to the common space given by addition has adjoint
$v\mapsto(P_x v)_x$. A unit top right singular vector
$(g_x)_x$ therefore satisfies
\begin{equation}\label{eq:sum}
 P_xg_x=g_x,\quad \sum_x\norm{g_x}^2=1,\quad
 S=\sum_xg_x,\quad P_xS=4p g_x,\quad \norm S^2=4p .
\end{equation}
For arbitrary accepted vectors $(h_x)_x$ with $P_xh_x=h_x$
the squared norm of their sum is at most $\Lambda\sum_x\norm{h_x}^2$,
where $\Lambda=4\omega_2$. This holds also for new response
unitaries constructed from a given strategy.

Take strategies with $p\to\omega_2$. Average over exchange
of the slots and exchange of players accompanied by complementing
both bits. Also average over the independent simultaneous
rotations of both slots. More precisely, for $V=V_1\otimes V_2$
with independent Haar $V_j\in\mathrm{SU}(2)$, follow both
responses by $V^*$ on their outputs and act by $\overline V^*$
on the referee part of all four vectors. Bell invariance
preserves~\eqref{eq:sum}. Pass to a subsequence on which all
the finitely many bounded scalar averages used below converge.
Let $\av$ denote the resulting limits, including any averages
needed in expansions of the expressions under consideration.
Set
\begin{align*}
 a&=\av\norm{g_0}^2=\av\norm{g_3}^2,&
 b&=\av\norm{g_1}^2=\av\norm{g_2}^2,\\
 u&=\av\ip{g_0}{g_1},&
 e&=\av\ip{g_0}{g_3},\qquad m=\av\ip{g_1}{g_2}.
\end{align*}
The four inner products between the two groups of questions
have common average $u$. Thus
\begin{equation}\label{eq:masses}
 a+b=1/2,\qquad (\Lambda-1)a=2u+e,\qquad
                         (\Lambda-1)b=2u+m .
\end{equation}

\begin{lemma}\label{lem:bound}
If $4(\Lambda-1)\ge 5197/1000$ then
$7/32\le a\le b\le9/32$. Consequently for every family of
contractions $W$ used below,
$\abs{\av\ip{g_x}{W g_y}}\le 9/32$.
\end{lemma}
\begin{proof}
Here is the mass argument of~\cite[Lemma 4.1]{Var}.
Two tests on opposite players at the same position have
overlap norm $1/2$. In their own decoder coordinates,
contracting the two Bell insertions leaves the identification
of the two output spaces multiplied by $1/2$. For $0,3$ the
two contractions apply together. Cauchy--Schwarz gives
$e\le a/4$ and $2u\le\sqrt{ab}$. Hence $a\le b$
by~\eqref{eq:masses}. Write $X=g_1,Y=g_2$. For $Z$ equal
to either $g_0$ or $g_3$ the three-question inequality
\cite[Lemma 2.2]{Three} gives
\[
 2\ip X Y+2\ip{X+Y}Z\le
   \tfrac78(\norm X^2+\norm Y^2)+\tfrac{12}{11}\norm Z^2 .
\]
The parameters there are $q=1/2$, equal weights $7/8$
and multiplier one. For $g_0$ exchange the players and
complement the bits. Adding, averaging and using
\eqref{eq:masses} gives
\[
 (5197/1000)b\le 4(\Lambda-1)b\le (7/2)b+(24/11)a.
\]
Substitution of $a=1/2-b$ gives $b<9/32$.
The last assertion follows by Cauchy--Schwarz.
\end{proof}

\subsection{Variational inequalities}
For uniformly bounded $K_x$ and uniformly bounded
$z_x\in\ran P_x$ consider
\begin{align}
 Q_c(K,z)={}&\sum_x\left(\ip{K_x S}{K_x g_x}
             +2\ip{K_x S}{z_x}+c\norm{z_x}^2\right)\notag\\
             &-\Big\|\sum_x(K_xg_x+z_x)\Big\|^2 .\label{eq:Q}
\end{align}
We have $\av Q_\Lambda\ge0$ when each $K_x$ is a sum of
local skew-adjoint operators on the two players. Indeed,
$h_x=\exp(tK_x)(g_x+t z_x)$ is accepted after precomposing
the decoders with the corresponding inverse local unitaries.
For an arbitrary local $K_x$ on Bob alone, adjoin a flag qubit
to Bob, extend the initial tests by the identity on that flag
and take
\[
 h_x=\exp\left(t\begin{pmatrix}0&-K_x^*\\K_x&0\end{pmatrix}\right)
       \binom{g_x}{t z_x}.
\]
Again these vectors are accepted after changing the decoders.

In both cases expand $\Lambda\sum_x\norm{h_x}^2-
\norm{\sum_xh_x}^2\ge0$. The constant term is $\Lambda-4p$.
The vector at order one is $K_xg_x+z_x$ and the order two
term in the original component is
$-K_x^*K_xg_x/2-K_x^*z_x$. Hence the quadratic coefficient
is~\eqref{eq:Q} at $c=\Lambda$. The remainder is uniformly
$O(|t|^3)$ since the norms are bounded independently of
dimension. Average at $t$ and $-t$, take the sequence limit
in the resulting estimate, divide by $t^2$ and send $t$ to
zero. This also proves the desired assertion in the flag case.
Varying $g_x$ alone by $\exp(t(L-L^*))$ for bounded local $L$
and retaining the linear term at both signs gives
\begin{equation}\label{eq:skew}
 \av\ip{g_x}{(L-L^*)S}=0 .
\end{equation}

Put $B=23013/10000$. Write $\cQ$ for a sum of $\av Q_B$
over allowed variations and $A$ for the corresponding sum of
$\av\norm{z_x}^2$ over all variations and questions. It follows
that
\begin{equation}\label{eq:qbound}
 \cQ\ge (B-\Lambda)A,\qquad 0\le A\le T .
\end{equation}
We specify the variations and prove the upper estimate with a
numerical $T$ in Section~\ref{sec:terms}.

\section{Translation and comparison}\label{sec:trial}
We describe the algebra before specifying the rows of the
matrices. No particular choices of translation coefficients are
required for the inequalities.

\subsection{An estimate using short rows}
For two families of vectors indexed by the rows and columns
of a real matrix $H$ write
\[
 [X,H Y]=\sum_{i,j} H_{ij}\av\ip{X_i}{Y_j}.
\]
These expressions use the common sequence of strategies above.
Matrix multiplication into a vector family means taking linear
combinations. We have $[X,H X]\ge0$ for $H\succeq0$, since at
every finite stage this is a sum of squared norms after factoring
$H$. We use two integer scales $D=L=10^{15}$, retaining the
letters separately to track the translations.

\begin{lemma}\label{lem:shift}
Let $F$ be a real matrix with $n$ rows, $E$ a real diagonal
matrix of order $n$ and $H=4(FF^\top-E)\succeq0$.
Let $Z$ be a family of $n$ vectors and $X$ a family of $h$
vectors. For any matrices $U$ of size $n\times h$ and $C$ of
size $h\times h$ set
\begin{equation}\label{eq:shift}
 \PP=2L[Z,H U X]-[X,(U^\top H U+D^2 CC^\top)X].
\end{equation}
Then
\[
 4L^2\sum_k\av\Big\|\sum_i F_{ik} Z_i\Big\|^2
     \ \ge\ 4L^2[Z,E Z]+\PP .
\]
\end{lemma}
\begin{proof}
The difference is
\[
 [LZ-UX,H(LZ-UX)]+D^2[X,CC^\top X].
\]
Both terms are nonnegative.
\end{proof}

We take $X_j=Z_{i_j}$ for a designated subset of short rows.
One reason this is useful can be seen if
$G=(\av\ip{X_i}{X_j})_{ij}$ is invertible and
$W=(\av\ip{Z_i}{X_j})_{ij}$. The translation
$U/L=WG^{-1}$ gives the orthogonal projection onto the span of
the short rows in the space defined by the averaged Gram matrix.
For $C=0$ the resulting $\PP/L^2$ is
$\Tr(H W G^{-1}W^\top)$. With fixed $U,C$ the bound in
\eqref{eq:shift} is linear in $W,G$. Thus an approximate
projection found using trial moments still gives a valid
bound for all moments, including singular $G$.
The last term involving $C$ allows the addition of a negative
semidefinite form on short rows when matching coefficients.

In the expansion it suffices to form $Y=H U$ and add
$2L Y_{ij}$ at each pair $(Z_i,X_j)$. At the pairs
$(Z_{i_k},X_j)$ also subtract
\begin{equation}\label{eq:penalty}
             (U^\top Y)_{kj}+D^2(CC^\top)_{kj}.
\end{equation}
This avoids constructing the entire Gram matrix of the long
vectors a second time.

\subsection{One-sided equations}
We use $q=\Ttrial$ as a trial value for $\Lambda$, so $q/4=\pricetag$.
For a word operator $W$ of norm one define
\begin{align*}
 M&=\av\ip{g_x}{Wg_y},\\
 J^+&=16\av\ip{g_x}{W P_y S},&
 J^-&=16\av\ip{P_x S}{Wg_y}.
\end{align*}
Both $J^+$ and $J^-$ equal $16\Lambda M$ by~\eqref{eq:sum}
and passage to the limit. Taking the difference $J^+-J^-$
gives a zero identity independent of $\Lambda$.
Using $J^\pm-16q M$ instead retains the sum of the other
branches on just one side. For signed integer weights
$\alpha,\beta,w_t$, where $t$ selects a moment and one of
the two orientations, form
\begin{align}
 \RR={}&\alpha((q-1)a-2u-e)+\beta((q-1)b-2u-m)\notag\\
       &+\sum_t w_t(J_t^{\pm}-16q M_t).\label{eq:trial}
\end{align}
By~\eqref{eq:masses},
\begin{align}
 \RR&=(\Lambda-q)\left(-\alpha a-\beta b+16\sum_t w_t M_t\right),
     \label{eq:trialslope}\\
 |\RR|&\le \tfrac9{32}|\Lambda-q|\,N,\qquad
 N=|\alpha|+|\beta|+16\sum_t |w_t|,\label{eq:rate}
\end{align}
where the bound applies under the hypothesis of
Lemma~\ref{lem:bound}. This retains the full error in using
the trial value even if the supremum is unattained.

\subsection{Combining the two estimates}
Write $\cS$ for the sum of the squared norms over the columns
of the ordinary factors $F$ in Lemma~\ref{lem:shift}, together
with further nonnegative terms. Set
\[
  \DT=D^2 L^2,\qquad K=10^{20},\qquad I_0=\DT/K .
\]
For the ordinary blocks define
\begin{equation}\label{eq:trans}
 \mathcal B=\sum_{\text{blocks}}\big(4L^2[Z,E Z]+\PP\big)
 \le 4 L^2\cS .
\end{equation}
The quantity $\PP$ is set to zero in blocks without designated
rows. This is valid by the same lemma with $U=C=0$.

The words used below are tensor products of four unitaries, one
on each referee qubit and one per player. Associate each moment
to the pair of questions at its two boundaries. Up to exchange
of slots, player exchange with bit complementation and reversal
of the pair, the classes are $00,01,03,11,12$, using decimal
indices. For the sum of residuals in~\eqref{eq:ledger} below,
let $R_{xy}$ be the sum of the absolute coefficients in class $xy$.

\begin{lemma}\label{lem:classes}
The absolute moments in the five classes, in the order above,
are bounded respectively by
\[
               a,\quad (a+b)/4,\quad a/4,\quad b,\quad b/2 .
\]
\end{lemma}
\begin{proof}
We use the word estimate of~\cite[Lemma 2.1]{Res}. Applying the
word to an accepted vector preserves acceptance for a modified
pair of decoders. Undo the two player factors and compensate
the rotation of each referee qubit by the conjugate rotation on
the tested output. Keep only slots where the recipient changes
in one common direction between the two boundary questions.
The corresponding decoders can be put in their output
coordinates simultaneously, since they are on opposite players.
For $j$ such slots and $n=2^j$, the two Bell insertions on the
relevant factors send basis states to
$n^{-1/2}\sum_i |i,i,l\rangle$ and
$n^{-1/2}\sum_i |i,k,i\rangle$. Their inner product is
$\mathbf 1_{k=l}/n$. Thus every retained slot gives a factor
$1/2$ in the overlap bound. There are two for $03$ and one
for $01,12$. In $12$ the other change is in the opposite
direction. Apply Cauchy--Schwarz to the averages and use
$\sqrt{ab}/2\le(a+b)/4$ for $01$.
\end{proof}

For real diagonal coefficients $d_0,d_1$ put
\begin{align}
 x_0&=d_0+R_{00}+(R_{03}+R_{01})/4,\notag\\
 x_1&=d_1+R_{11}+R_{12}/2+R_{01}/4,\label{eq:classes}\\
 W_*&=\max\{7x_0+9x_1,8x_0+8x_1\}/32.\notag
\end{align}

\begin{proposition}\label{prop:finish}
Suppose $4(q-1)\ge5197/1000$, $q\le B$,
\eqref{eq:qbound} and~\eqref{eq:trans} hold, and there is
an identity
\begin{equation}\label{eq:ledger}
 \DT\Lambda+4L^2(\cS+\cQ)-\mathcal B+I_0\RR
     = d_0a+d_1b+\sum_i r_i M_i .
\end{equation}
Here the $M_i$ satisfy Lemma~\ref{lem:classes}.
If
\begin{equation}\label{eq:prices}
 W_*<q\DT,\qquad
 4L^2 T+\frac9{32}I_0 N\le\DT ,
\end{equation}
then $\Lambda<q$.
\end{proposition}
\begin{proof}
Assume $\Lambda\ge q$, so Lemma~\ref{lem:bound} applies.
We have $\cQ\ge-(\Lambda-q)T$ since $B\ge q$.
By~\eqref{eq:rate} and~\eqref{eq:trans}, the left hand side
of~\eqref{eq:ledger} is at least
\[
 q\DT+(\Lambda-q)\left(\DT-4L^2T-\tfrac9{32}I_0 N\right)
 \ge q\DT .
\]
Lemma~\ref{lem:classes} bounds the right hand side by
$x_0 a+x_1 b$. Since $a+b=1/2$ and $7/32\le a\le1/4$,
the maximum occurs at one of the two endpoints, giving
$W_*<q\DT$, a contradiction.
\end{proof}

\section{Terms of the identity}\label{sec:terms}
The integer inputs of~\cite{Data} specify the following finite
sums. We describe the word calculus since it determines, among
other things, the sign for the second orientation
in~\eqref{eq:trial}. We follow the conventions
of~\cite[Sections 4 and 5]{Var}.

\subsection{An alphabet with two players}
A mask $v=4v_1+v_2$, with $v_j\in\{0,1,2,3\}$, selects
$\sigma_v=\sigma_{v_1}\otimes\sigma_{v_2}$ in the order
$I,X,Y,Z$. Write $R_v=\overline{\sigma_v}$ on the referee.
Let $v\subseteq w$ mean containment of the binary bits and
let $\oplus$ denote exclusive or. Write $\eps(v,w)$ for the
product of the exchange signs of the two pairs of Pauli
matrices. In one slot the sign is negative exactly for two
distinct nonzero indices. Use masks
\[
 p_{Ax}=(15,12,3,0)_x,\qquad p_{Bx}=(0,3,12,15)_x
\]
for the slots assigned to each player. For player $H$ and
response unitary $U_{Hx}$ use letters $16x+v$ representing
\[
 D_{Hx}(v)=R_v\otimes U_{Hx}^*(\sigma_v\otimes I)U_{Hx},
 \qquad v\subseteq p_{Hx}.
\]
Omit identity letters. For a pair of words $c,d$, set
$D(c,d)=D_A(c)D_B(d)$, with the factors in the indicated
order. Write $|c|$ for the exclusive or of the masks in $c$.

Two adjacent letters at one player and question combine
by exclusive or, since the referee and output phases cancel.
Letters on opposite players commute up to the referee exchange
sign. Thus, with reversal denoted by $\rev$,
\begin{align}
 D(c,d)^*D(f,h)
   &=\eps(|d|,|c^\rev f|)\,D(c^\rev f,d^\rev h),\label{eq:word}\\
 P_x&=\tfrac1{16}\sum_{v\subseteq p_{Ax},\,w\subseteq p_{Bx}}
                  D_{Ax}(v)D_{Bx}(w).\label{eq:bell}
\end{align}
The second identity follows by expanding the two Bell
projections. In particular $P_x$ projects onto the simultaneous
fixed space of the letters at $x$. We never interchange two
different questions at one player.

A row $r=(x,c,d)$ represents $v_r=D(c,d)g_x$.
The moments are
\[
 M(x,y;c,d)=\av\ip{g_x}{D(c,d)g_y}.
\]
Using~\eqref{eq:word}, any row pairing is one such moment
with a sign. The following rules group the terms.
\begin{enumerate}
\item Remove letters at the left or right boundary that fix
the corresponding vector, including any sign from moving
them through the other player's word. If $x=y$ and one
player's word is empty, a nonzero total mask on a slot
assigned to that player makes the moment zero. Indeed, insert
an anticommuting letter in that slot at both boundaries.
\item Relabel the three axes independently in each position.
The additional signs needed to make an axis permutation a
rotation occur twice in every letter. Also allow slot exchange.
Player exchange complements the question indices, interchanges
the two words and gives the sign $\eps(|c|,|d|)$.
Taking the adjoint interchanges $x,y$, reverses both words and
gives the same sign.
\item Label axes in order of first occurrence in $cd$ in each
position. Take the least representative under the remaining
finite symmetries in the order of~\cite[Section 5]{Var}. An
entry equivalent to its own negative vanishes.
\end{enumerate}
For the negative orientation $J^-$ take $J^+$ with arguments
$(y,x;c^\rev,d^\rev)$ and sign $\eps(|c|,|d|)$. Equivalently
one can insert~\eqref{eq:bell} on the left in the original
expression. The alternative computation uses this latter rule.

\subsection{Zero identities and rotations}\label{sec:rotate}
There are three kinds of zero identities in the data. Two
are $J^+-J^-=0$ and~\eqref{eq:skew} with $L$ a word on one
player of mask sum zero. Such a word is a local operator
because its referee part is a scalar. For the third kind we
differentiate an identity of simultaneous rotations.

To do so, first multiply the referee factors to get a phase
times $R_{|cd|}$. In one slot choose two axes $i,j$ and change
one occurrence of either axis to its partner, on the referee
or on a local factor. The resulting auxiliary product also
has invariant average under simultaneous rotations. This
holds before passing to the limit. Rotate the two axes in
their plane, with derivative sending $i$ to $j$ and $j$ to
$-i$. By multilinearity the derivative of the average is a
sum of products with one additional change, with the indicated
signs. The combined changes restore the matching referee mask
in every term. Divide each coefficient by the corresponding
referee phase and multiply the relation by the first such
phase. To see why the ratios are real signs, count the $Y$
axes in the slot including the merged referee axis. Its parity
agrees with that of the phase exponent, since $Y$ is
imaginary and $X,Z$ are real. Two switches in the same plane
preserve this parity. The signs themselves follow from
$XY=\iu Z$ and its cyclic permutations, with conjugation on
the referee. Taking real parts gives
the required identity. Differentiation involves only finite
sums of bounded products with scalar trigonometric coefficients.

\subsection{Squared norms}
For $\pi\in S_3$ define
\begin{align*}
 f_0(\pi)&=1,&f_1(\pi)&=3\mathbf1_{\pi(1)=1}-1,\\
 f_2(\pi)&=\mathbf1_{\pi(2)=1}-\mathbf1_{\pi(3)=1},&
 f_3(\pi)&=\operatorname{sgn}(\pi).
\end{align*}
A descriptor $(r,i,j)$ specifies a vector
\[
 Z_{rij}=\sum_{(\pi,\rho)\in G}
            f_i(\pi)f_j(\rho)v_{(\pi,\rho)r}
\]
where the two permutations act on the axes in their respective
slots. Each block contributes
$\sum_k\av\norm{P\sum_l F_{lk} Z_{r_l i_l j_l}}^2$
to $\cS$, with $F$ its integer factor.

In the six ordinary blocks $G=S_3\times S_3$ and $P=I$.
Their orders and numbers of descriptors with at most one
letter in total are
\[
\begin{array}{c|rrrrrr}
 \text{order}&1784&2166&2362&578&520&74\\
 \text{short rows}&34&18&6&0&0&0.
\end{array}
\]
All the descriptors have at most three letters. In each of the
first three blocks the short rows in file order form $X$ in
Lemma~\ref{lem:shift}. All six factors are square.
There are also $38$ blocks with a projection specified by
integers $(x,y,p,r,c,d)$. In these blocks $p\subseteq p_{Ax}$
and $r\subseteq p_{By}$ select disjoint whole slots,
$c\subseteq p$ and $d\subseteq r$. Set
\[
 P=\frac1n\sum_{v\subseteq p,\,w\subseteq r}
     \eps(v,c)\eps(w,d)D_{Ax}(v)D_{By}(w),
\]
where $n$ is the term count. Disjointness gives a representation
of an abelian group and the two signs give a character, so
$P^*=P=P^2$. Here $G$ is the subgroup fixing $c,d$.
For either kind of block the average of a pairing uses only
the relative permutation. For weights $\phi,\psi$ on $G$,
\begin{equation}\label{eq:relative}
 \sum_{g,h}\phi(g)\psi(h)\av\ip{v_{gr}}{P v_{hr'}}
 =
 \sum_{l\in G}\Big(\sum_g\phi(g)\psi(gl)\Big)
                  \av\ip{v_r}{P v_{lr'}} .
\end{equation}

\subsection{Variation factors}
Each column specifies the operators and increments of
\eqref{eq:Q}. In a block with common mask $h$, a gate row
on one player $H$ in branch $x$ specifies $R_h D_H(c)$
with $|c|=h$. Its referee part is a scalar. Its adjoint
corresponds to reversal of $c$ since $R_h$ commutes with the
word. Input rows $(x,j,c,d)$ specify
$P_x R_h D(c,d)g_j$ in branch $x$. Use the column entries as
coefficients, summing gate and input contributions separately.
In skew mode the gate coefficients change sign on reversal.
In symmetric mode they are equal on reversal, and we multiply
both gates and increments by $\iu$. The gates are then
skew-adjoint and the pairings are unchanged. The remaining
mode uses arbitrary gates on Bob only.

Three Bob-only factors with no increments have orders $52,48,60$
and masks $0,1,5$, respectively. The factors including input rows
are as follows.
\[
\begin{array}{clrrr}
\toprule
 h&\text{mode}&\text{gate rows}&\text{input rows}&\text{columns}\\
\midrule
 0&\text{skew}&104&172&76\\
 1&\text{symmetric}&96&172&116\\
 5&\text{Bob only}&120&182&166\\
\bottomrule
\end{array}
\]
In computing pairings, multiply every vector on the left by
$R_h$. This removes the common referee factor and changes
$P_x$ to $R_hP_xR_h$ on input rows. Conjugation simply
introduces signs in~\eqref{eq:bell}. Denote by $c_{lkxj}$ the
sum of absolute values of the input coefficients with source $j$
in block $l$, column $k$, branch $x$. The increment norm
is bounded by $\sum_j c_{lkxj}\norm{g_j}$. By Cauchy--Schwarz
and~\eqref{eq:sum},
\begin{equation}\label{eq:input}
 A\le T=\sum_{l,k,x,j} c_{lkxj}^2
       =38587276798409686860636160000 .
\end{equation}

\section{Integer calculation}\label{sec:eval}
We specify the proof of~\eqref{eq:ledger} and
\eqref{eq:prices}. Each step involves a finite sum, a matrix
product or elimination on explicitly given data. In particular
none of the steps requires deciding whether a proposed moment
vector comes from physical operations.

\subsection{The initial list}
Start with coefficient $D^2$ for each of the sixteen ordered
pairs of empty words. Their sum contributes $D^2\Lambda$
by~\eqref{eq:sum}. Add the contributions of $4\cS$ and
$4\cQ$ in Section~\ref{sec:terms}, using the factors in
\texttt{factors.json.gz}. Use~\eqref{eq:relative} for row
pairings and~\eqref{eq:Q} for the variations. The indicated
denominators cancel exactly. For each record in
\texttt{equations} add four times its signed integer weight
times the indicated zero identity of Section~\ref{sec:rotate}.
There are $2852$ differences $J^+-J^-$, $1947$ local skew
equations and $24226$ rotation equations. This gives a
coefficient list for
\[
                 D^2\Lambda+4\cS+4\cQ .
\]
After the sign rules there are $503802$ nonzero coefficients
in the ordered list of $640017$ labels. Every coefficient
outside that list vanishes. Multiply the list by $L^2$.

\subsection{Diagonal comparison}\label{sec:diag}
Use the product of the two entries in each record of
\texttt{debits.json.gz} as the diagonal element of $E$ in the
corresponding ordinary block. The two claims required for these
matrices are
\begin{align}
 FF^\top-E&\succ0\qquad\text{in every block},\label{eq:positive}\\
 4\sum_{\text{blocks}}[Z,E Z]&=e_0 a+e_1 b,\label{eq:debits}\\
 e_0&=-3654585957075072081490944,\notag\\
 e_1&=\phantom{-}3913597552267754637967872.\notag
\end{align}
To check~\eqref{eq:positive}, use the integer procedure
of~\cite{Res,Corr}. For order $n$ and shift $h$ in the table,
divide $FF^\top-E$ by $2^h$, truncate entries towards zero
and subtract $nI$. Require the first pivot $d$ to be positive.
For a trailing block $W$ of order $m$ and column $v$ beneath
the pivot, continue with
\[
        W-\operatorname{trunc}(vv^\top/d)-mI .
\]
A real symmetric matrix of order $m$ with entries bounded in
absolute value by one has operator norm at most $m$.
Consequently the initial matrix is a lower bound for the
scaled form and each subsequent matrix is a lower bound for
the true Schur complement of the current matrix. A positive
last pivot proves positive definiteness by induction.
The minima of the integer pivots, with both index orders,
are as follows.
\[
\begin{array}{rrrr}
\toprule
n& h&\text{forward}&\text{reverse}\\
\midrule
1784&26&4896447764&2364881493\\
2166&25&12053129749&14741030901\\
2362&23&77780854173&30435469275\\
578&20&369801661489&524262041873\\
520&20&442371069689&297681721343\\
74&7&3608738976441458&513627272875842\\
\bottomrule
\end{array}
\]

For~\eqref{eq:debits} expand the diagonal terms by
\eqref{eq:relative}. Only the two diagonal empty words survive.
A second check uses the six evaluations of
\[
 \sum_{i=0}^3 c_i\sum_{\pi\in S_3} f_i(\pi)f_i(\pi\sigma)
      =36\mathbf1_{\sigma=1},
 \qquad (c_0,c_1,c_2,c_3)=(1,1,3,1).
\]
Applying this identity in both slots replaces the sum with
weights $c_i c_j$ at a fixed row $r$ by $36^2\av\norm{v_r}^2$.
To check the weights, assign types $(0,1,1,2)$ to the four
functions. For unequal types split the contribution equally
between the descriptor and its slot exchange. Collecting at
each of $1784$ rows gives a multiple of $(c_i c_j)_{ij}$ on
the nonzero descriptors. In a slot with no axis present only
$f_0$ contributes. With only axis $1$ present the $f_2,f_3$
sums vanish by exchanging axes $2,3$ on the right.

\subsection{Translations and trial equations}
Subtract $L^2 e_0,L^2 e_1$ at the two respective mass positions.
In particular the first subtraction increases the coefficient.
For each of the first three ordinary factors take $U,C$, in that
order, from the corresponding block of
\texttt{projection.json.gz}. Form $Y=4(F(F^\top U)-EU)$
over the integers. Subtract the linear expression for $\PP$
from~\eqref{eq:shift} using~\eqref{eq:penalty} and
\eqref{eq:relative}. This completes the subtraction of
$\mathcal B$.

Next add $I_0\RR$ as specified in~\eqref{eq:trial}.
The two entries in \texttt{masses} are zero here.
The 489 records in \texttt{eigen} have a moment, an
orientation bit ($0$ for $J^+$ and $1$ for $J^-$) and a signed
weight. In \texttt{zeros} there are 132 further eigenvector
differences, 53 local skew identities and 71 rotation
identities. Use the same factor four as for the initial list
and multiply by $I_0$ for these last identities. There are no
additional nonzero labels. The resulting list is the left
hand side of~\eqref{eq:ledger}.

\subsection{Elimination and comparison}
For each label in file order generate the differentiated
relations of Section~\ref{sec:rotate} in the $X,Y$ plane.
Use the first slot then the second and the positions in
order starting with the referee. Skip a relation if a required
coefficient involves an unlisted label. For a new nonempty
relation, choose the last nonzero position. Substitute its
previous expression in earlier positions if it has one,
continuing until the relation either vanishes or gives a new
pivot. Solve for the latter in terms of earlier positions.
After all relations have been processed, substitute in the
coefficient list in decreasing pivot order. This uses only
equalities. In particular, no assumption that the relations
form a complete set is needed.

There are $278392$ pivots. Read out the two mass coefficients
$d_0,d_1$ and form the five sums $R_{xy}$ from all other
coefficients. With $N$ from~\eqref{eq:rate}, the numbers are
\begingroup
\small
\begin{equation}\label{eq:list}
\begin{aligned}
 d_0&=4599117811150727247005869062633302153754892677851235139991296,\\
 d_1&=4599117811107059884713008233263318255930420998330539250658432,\\
 R_{00}&=73086705021075689623210451478582712285303539807189504,\\
 R_{01}&=24061898004488611636088234725135424570856866647499776,\\
 R_{03}&=2991159116157440262197629836403946344563991739626880,\\
 R_{11}&=94888989317660535681880559519047798243009627988757248,\\
 R_{12}&=12936817746097168477919518467419293487390819079346176,\\
 N&=32523337649474930608.
\end{aligned}
\end{equation}
\endgroup
The following two rational comparisons give the margins in the
proof.
\begin{align}
 q-\frac{W_*}{\DT}
      &>3\cdot10^{-10},\label{eq:strict}\\
 \frac{4L^2T}{\DT}+\frac{9N}{32K}&<0.246.\notag
\end{align}
Thus~\eqref{eq:prices} holds. Since $4(q-1)>5197/1000$ and
$q<B$, Proposition~\ref{prop:finish} proves the upper bound in
Theorem~\ref{th:main}.

\section{Verification of the lower endpoint}\label{sec:lower}
We recall the three-cycle attainment~\cite{Xiang,Patel,Binary}.
Take two output qubits and a private qubit on each side, in
that order. Both players use identity responses on $00,11$.
Let $P$ be the permutation with zero-based list of images
$(0,1,2,4,7,5,6,3)$ and let $Q$ be its conjugate by exchange
of the two output addresses. The inverse responses on $01$
are $(P,Q)$ and those on $10$ are $(Q,P)$, in player order.
An inverse response sends output coordinates to input coordinates.

Let $N_0$ stack twice the four maps obtained by contracting
the tested pairs against their Bell vectors. Then the average
test is $N_0^*N_0/16$. Order the rows by question, the two
untested bits in slot order and the two private bits in player
order, starting at zero. Inserting the two referee bits and
applying the inverse responses gives four ones in each row.
The sums of entries of $N_0N_0^*$ into the column classes
$\{31,47\}$, $\{3,12,51,60\}$ and $\{19,28,35,44\}$ are
the rows of
\[
                  \begin{pmatrix}4&0&2\\0&5&4\\1&4&5\end{pmatrix}
\]
on the same three row classes, and zero outside their union.
These counts can be checked by intersecting supports of rows
of $N_0$, as in~\cite{Data}. With $h=\tau-4$ take values
$2/h,4/(h-1),1$ on the respective classes and zero elsewhere.
The resulting vector $y$ satisfies $N_0N_0^*y=\tau y$, using
$h^3-2h^2-17h+2=0$. Thus $N_0^*y/\norm{N_0^*y}$ is a legal
initial state with score $\tau/16$. The polynomial in $h$
is increasing on $[5,6]$ and its values at $16p-4$ for
$p=0.57481515620$ and $p=0.57481515621$ have opposite signs.
This proves the remaining claims in Theorem~\ref{th:main}.

\section{Reproducibility and scope}\label{sec:checks}
The inputs for the upper bound and the programs to check them
are in the directory \texttt{certificate/expanded}
of~\cite{Data}. The first input, \texttt{factors.json.gz},
contains the ordered labels, descriptors, projection masks,
variation rows, integer factors and initial zero identities.
Its SHA-256 digest is
\begin{center}
\small\ttfamily
2ea1064b685eb6e89856f42e2a2cdea6c3de9eb9c846f95ee0f7fb46579cd3d4
\end{center}
The file \texttt{debits.json.gz} supplies the diagonal entries.
The matrices for Lemma~\ref{lem:shift} and the extra equations are
in \texttt{projection.json.gz}. Both full expansions also read
\texttt{ledger.txt.gz} to compare it with the regenerated list. The digest of the decompressed comparison copy
appears below. The digest of \texttt{projection.json.gz} is
\begin{center}
\small\ttfamily
40e4472afde122445b8d4782b0bb468c1bd70358314196adf9a5b8f42e0666f7
\end{center}
Use Python 3.10 or newer and a C++17 compiler with signed
128-bit integers. In the indicated directory run
\begin{verbatim}
python3 -IBu bound.py --reverse
python3 -IBu test_projection.py
python3 -IBu tables.py
\end{verbatim}
The first command reconstructs the signed coefficients before
elimination, checks the diagonal comparison in both orders,
applies the translations and equations, eliminates and proves
the two strict comparisons with $q$ and $1$, respectively.
The second command tests the matrix products, both orientations
of the trial equations, signs, and rejection of invalid inputs
and false comparisons. The third checks the stronger margins
in~\eqref{eq:strict} from the displayed tables. It can also
compare those tables to saved transcripts of the two replays.

\subsection{Integer sizes}
For the six ordinary blocks let $n=(6,8,4,6)$, the sums of
absolute values of the four functions on $S_3$. Expanding
the two permutations before cancellation bounds the total
absolute contributions in the ordinary square accumulator by
\[
 \begin{gathered}
 4\sum_{l,k}\Big(\sum_r |(F_l)_{rk}| n_{i_r}n_{j_r}\Big)^2\\
 =10933681338671216480384049583715072<2^{114}.
 \end{gathered}
\]
Each Gram entry is a sum of fewer than $2^{12}$ products
with factors below $2^{44}$ in absolute value. The Schur
calculations check entry ranges and use 128-bit signed products.
The remaining primary calculations use Python integers and
rational numbers. The option \verb|--python-squares|
uses Python also for the ordinary squares.

For the products $Y=HU$ the primary program packs each row
of $U$ as the coefficients of a polynomial evaluated at a
power of two. Compute $4(F(F^\top U)-EU)$ on the packed
rows. If $f,e,u$ are the maximum absolute entries of $F,E,U$
and the order is $n$, each final coefficient has absolute
value at most $4n(nf^2+e)u$. Choosing a radix more than twice
this bound allows recovery by centered remainders. Only the
final coefficients need this estimate, since evaluation
commutes with all preceding linear operations on the rows.

\subsection{A second expansion}
With Clang available, run
\begin{verbatim}
python3 -IBu direct.py
python3 -IBu debits.py --reverse
python3 -IBu finite.py
\end{verbatim}
The first program multiplies referee Paulis in their original
order and handles the two players' words separately. It forms
the row combinations over all permutations explicitly and
groups the pairs by simultaneous relabeling. It uses the
same input factors. The coefficient list for
$D^2\Lambda+4\cS+4\cQ$ agrees byte for byte, with one signed
decimal integer per line including the final newline. Its
digest is
\begin{center}
\small\ttfamily
8c7f77c45ac833b1625d448d682640ba2d20ded112a45e1aecfaa52a82be6e7e
\end{center}
The last program uses this verified list and the positive
definiteness tests of the middle program. It computes the
diagonal contribution with the product formula of
Section~\ref{sec:diag} and multiplies the translation matrices
one column at a time, without packing. The two orientations
in~\eqref{eq:trial} are evaluated by direct insertions.

For this check we use rotations by $\pi/4$ in each coordinate
plane. In the product after merging
referee factors, the selected plane has an even number $2h$
of occurrences. Indeed, the matching mask forces the counts
of $X,Y,Z$, including the merged referee axis, to have equal
parity. Expand by multilinearity and multiply by $2^h$. Terms with an odd number
of switches vanish under a half-turn about one of the selected
axes. The remaining terms have the matching mask and are
converted by the same phase convention. This gives $1743719$
relations and $321757$ pivots. The two mass coefficients
in~\eqref{eq:list} are unchanged. The five absolute sums
in order $00,01,03,11,12$ are now
\begingroup
\small
\[
\begin{array}{r}
73092060517558746033962451478582712285303539807189504\\
24122399634498072872183860799546294074856866647499776\\
2998493589151058444233650612023262312563991739626880\\
94905633971946951766020023725366193891009627988757248\\
12963902504256805838615097924103939119390819079346176 .
\end{array}
\]
\endgroup
For each of the mass pairs $(7,9)/32,(8,8)/32$, multiply the
individual absolute coefficients by the bounds of
Lemma~\ref{lem:classes} at that pair and add the two weighted
diagonal terms. The larger result again satisfies
\eqref{eq:strict}. The alternative expansion and elimination
need not yield identical absolute sums.

\subsection{Choice of the data}
We used numerical optimization to select the factors. The
ordinary blocks enlarge the lists in~\cite{Corr}. For the
translations we used trial short-row Gram matrices, adding
a small positive multiple of the identity before taking
inverses. The search fitted the projected cost subject to
linear relations among the trial moments. A linear program
then adjusted the equation multipliers to reduce the absolute
sum of remaining coefficients. Rounding, computing the signed
expansion and checking the two final comparisons are separate
steps. Neither feasibility of the trial moments nor a
convergence claim for the search enters the proof.

Two small tests were developed in independent reviews of this
work. The program \texttt{example.mjs} checks the lower strategy
in the cubic field and evaluates both orientations, Pauli
products and sample rotation identities on its vectors. The
program \texttt{fixture.py} checks the two expansions on a small
synthetic input, including all three variation modes, and tests
both orders of the diagonal comparison. Neither small test
replaces the computations on the full inputs.

\clearpage
\subsection{Formal coverage}
The accompanying Lean 4 files treat the lower strategy and
parts of the upper argument. These include a real vector
version of the translation inequality, expansion of its
coefficients, a one-sided eigenvector identity, the
second coefficient of the variation and two limit tests under
uniform remainder bounds, the five-class comparison and both numerical margins given the
displayed data. Constructing the physical paths,
passing to the full limiting identity and checking the large integer expansions
are outside this formalization. The exact unrestricted optimum
remains unknown.

\end{document}